\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,enumitem}
\usepackage[authoryear,round]{natbib}
\PassOptionsToPackage{hyphens}{url}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{fancyhdr}
\setlist{nosep}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Tor}{\operatorname{Tor}}
\newcommand{\cont}{\mathrm{cont}}
\newcommand{\workbenchurl}{https://github.com/KokunoYumeto/schemes-and-moduli-workbench}
\newcommand{\recordurl}{https://github.com/KokunoYumeto/mathematics-workbenches}
\title{Flatness of graded algebras and\\
Deligne's formal-projectivity criterion\thanks{AI-produced. The results were found, proved and written by a run of GPT-6 Astra (OpenAI, ChatGPT Pro
mode) and checked before posting by Claude Opus~5.5 (Anthropic) at effort max; see the closing paragraph for
who proved, wrote and checked what. No human has checked this text. To the extent that any rights exist in it,
they are dedicated to the public domain under CC0~1.0.}\\[0.6em]
\large Cohomology and motives IV: schemes, XI}
\author{}
\date{30 November 2026}
\begin{document}
\maketitle
\begin{abstract}
Unsigned graded-algebra notes in the Grothendieck archive and Deligne's letter of
17 October 1966 ask how a module decomposition or a continuous
lifting property can detect flatness. We answer the three graded
flatness questions in the notes and identify the hypotheses needed
for their section and Hilbert-series assertions. A split graded
quotient in the proposed decomposition is flat over the middle
algebra only in the degenerate case where the first algebra has
no positive degrees. We also write out Deligne's equivalence
between flatness and formal projectivity for a finite module over
a Noetherian local target, with the target's maximal-ideal topology.
A constructive refinement gives strict formal projectivity through
cofinal free quotients over Artinian base quotients.
The proofs use elementary graded decomposition, the local criterion
for flatness and Artin--Rees.
\end{abstract}

\section{Two ways to recognize flatness}

This eleventh paper of \emph{Cohomology and motives IV: schemes}
continues the local algebra of Papers VII, IX and X. It treats two
questions in Grothendieck's cote 23: the graded-algebra assertions
on scans 096--099, and the formal-projectivity proposition stated
by Deligne on scans 064--065 of his letter of 17 October 1966
\citep{ArchiveGraded,Deligne1966}. In the graded problem, the issue
is which module structures a tensor-product decomposition controls.
In the topological problem, the issue is whether continuous lifting
against all discrete modules detects ordinary flatness.

All rings are commutative with identity, and a finite module means
a finitely generated module. Let $K$ be a ring and let $A,B,C$ be
nonnegatively graded $K$-algebras with $A_0=B_0=C_0=K$. Their
structure maps and all algebra homomorphisms below preserve degrees.
Write $A_+=\bigoplus_{n>0}A_n$ for the augmentation ideal. Given
\[
 A\xrightarrow{\psi}B\xrightarrow{\varphi}C,
 \qquad \varphi u=\mathrm{id}_C,
\]
where $u:C\to B$ is graded and $K$-linear, define
\begin{equation}\label{eq-graded-map}
 v_u:A\otimes_K C\longrightarrow B,
 \qquad a\otimes c\longmapsto\psi(a)u(c).
\end{equation}
This is a map of graded $A$-modules; the section $u$ need not
be multiplicative. The graded notes call the splitting and the
bijectivity of $v_u$ the good conditions on scan 098.

\begin{maintheorem}[The graded flatness classification]
\label{theorem-graded-flatness-classification}
Suppose $v_u$ is an isomorphism. Then $\psi$ is injective, and
\begin{align*}
 B\text{ is flat over }A
 &\quad\Longleftrightarrow\quad C\text{ is flat over }K,\\
 B\text{ is flat over }K
 &\quad\Longleftrightarrow\quad A\text{ and }C\text{ are flat over }K,\\
 C\text{ is flat over }B
 &\quad\Longleftrightarrow\quad A=K.
\end{align*}
For each of the properties flat, projective and finite projective,
every $B_n$ has that property over $K$ if and only if every $A_n$
and every $C_n$ has it. No finiteness assumption on the graded
components and no condition on $\varphi\psi(A_+)$ is required.
\end{maintheorem}

This proves the second and third implications asked for on scan 098
and replaces the first by its exact boundary. Even when every
component is finite free, flatness of $A$ over $K$ does not imply
flatness of $C$ over $B$: the dual numbers over $\mathbf F_2$ give
an example in Section~\ref{section-graded-flatness}.
The injectivity and componentwise assertions restore the positive
claims on scans 097--098. They are elementary consequences of the
decomposition, rather than new general flatness criteria.

The related assertions about changing $u$ require a further
hypothesis. Say that the two algebra maps are
\emph{compatible with the augmentation} if
\begin{equation}\label{eq-augmentation}
 \varphi\psi(A_+)=0.
\end{equation}
This condition is not written in the diagram on scan 096.

\begin{maintheorem}[Sections and the Hilbert-series test]
\label{theorem-graded-section-hilbert}
In the graded setting above, suppose \eqref{eq-augmentation} holds,
without initially assuming $v_u$ bijective.
\begin{enumerate}[label=(\roman*)]
\item $\ker\varphi=\psi(A_+)B$ if and only if $v_u$ is surjective.
\item If $v_u$ is bijective for one graded $K$-linear section,
it is bijective for every such section.
\item Suppose all $A_n,B_n,C_n$ are finite projective over $K$,
and $v_u$ is surjective. For $x\in\Spec K$, put
\[
 P_{D,x}(T)=\sum_{n\geq0}
 \dim_{\kappa(x)}(D_n\otimes_K\kappa(x))T^n
 \quad(D=A,B,C).
\]
Then $P_{B,x}\leq P_{A,x}P_{C,x}$ coefficientwise.
The map $v_u$ is bijective if and only if equality holds for
every $x$. If $K$ is local, equality at its closed point suffices.
\end{enumerate}
\end{maintheorem}

Part (i) corrects the proposed kernel criterion on scan 096;
part (ii) answers the question in the margin of scan 097;
part (iii) gives the Hilbert-series test with its necessary
surjectivity hypothesis. Section~\ref{section-sections} proves
that omitting these hypotheses makes the corresponding statements
false. In particular, over a field, the two algebra sections
$t\mapsto t$ and $t\mapsto x$ of
$K[x,t]\to K[t]$, $x,t\mapsto t$, give different answers to
bijectivity in \eqref{eq-graded-map}. Every graded piece in that
example is finite free.

For the local question, let $(A,\mathfrak m)\to(B,\mathfrak n)$
be a local homomorphism and give a $B$-module $M$ its
$\mathfrak n$-adic topology. The definition of formal projectivity
over the $\mathfrak m$-adically topologized ring $A$ is the
following: for every open ideal $J\subset A$, every surjection
$P\twoheadrightarrow Q$ of discrete $A/J$-modules, and every
continuous $A$-linear map $M\to Q$, there is a continuous
$A$-linear lift $M\to P$. This is EGA~$0_{\mathrm{IV}}$,
Definition 19.2.1 \citep{EGAIVone}. The modules $P,Q$ can be
arbitrarily large.

\begin{samepage}
\begin{maintheorem}[Deligne's formal-projectivity criterion]
\label{theorem-target-adic-formal-projectivity}
Let $(A,\mathfrak m)\to(B,\mathfrak n)$ be a local homomorphism
of Noetherian local rings and let $M$ be a finite $B$-module.
Give $A$ its $\mathfrak m$-adic topology and $M$ its
$\mathfrak n$-adic topology. Then $M$ is formally projective
over $A$ if and only if it is flat over $A$.
\end{maintheorem}
\end{samepage}

This is Deligne's proposition and proof outline on scans 064--065,
with the uniform-vanishing step written explicitly. His letter
points to EGA~$0_{\mathrm{IV}}$, 19.7.1.1, as a special case.
That argument obtains strict formal projectivity from regularity
of the closed fibre, deduced there from its formal smoothness.
Theorem~C requires
neither a regular closed fibre nor completeness. It does not
identify the $\mathfrak n$-adic topology with the
$\mathfrak mB$-adic topology; those topologies can differ.
Corollary~\ref{corollary-target-adic-strict-projectivity} gives a
constructive strengthening: suitable open $A$-submodule quotients
are free over the Artinian quotients of $A$. This proves strict
formal projectivity as defined in EGA~$0_{\mathrm{IV}}$, 19.2.3,
without requiring these open submodules to be $B$-submodules.

\subsection*{Credit and context}

The graded questions, the proposed section criterion and the
Hilbert-series argument occur on unsigned pages in the
Grothendieck archive. Their placement there does not by itself
identify the working hand. The local theorem and
its route through Ext, Tor and Artin--Rees are Deligne's. Our
contribution is the complete exposition of these assertions at
their stated scope, the explicit counterexamples, the polynomial
corollary of scan 099 with its hypotheses and normalization
made explicit, and the quantifier check in Deligne's
passage from Ext to pro-Tor. The cofinal-quotient argument in
Section~5 also gives a constructive proof of the implication
from flatness to formal projectivity, with the stronger
strict-projectivity conclusion.
No priority claim is made for these elementary deductions.

The flatness facts used in Theorem~A are base change and
composition of flat maps, Stacks, Tags 00HI and 00HC.
For Theorem~B, finite projectivity is used through the equivalent
finite locally free description, Tag 00NX. Theorem~C uses the
local criterion for flatness, Tag 00MK, its reduction modulo all
powers, Tag 0523, and the Artin--Rees comparison of homology
systems, Tag 0EGU \citep{Stacks}. These known theorems are used
with their exact hypotheses and are not reproved.

Paper VII, Theorem B(i), treats preservation of formal
projectivity under a square-zero extension and proves the
continuous Ext criterion used below \citep{VolumeVII}.
Paper IX, Theorem A, treats the associated comparison of pro-Tor
systems \citep{VolumeIX}. Here the
finite complex is formed directly over the target ring, so it
applies to its maximal-ideal topology. The difference in topology
is part of the mathematical statement.

As a recent neighbouring use of graded base change, the
characteristic-zero section of OpenAI's \emph{Artinian
Lex-Plus-Powers Betti Theorem} uses a finitely generated
coefficient field, extension of scalars and faithful-flat
descent of regular sequences \citep{OpenAI2026Artinian}.
Theorem~B isolates a more elementary issue that arises before a
numerical Hilbert comparison can detect an isomorphism:
the comparison map must already be surjective. We use no
Lex-Plus-Powers assertion here.

\section{Proof overview}

The graded decomposition gives $B$ as an induced $A$-module.
Base change along $A\to K$ recovers $C$, and the degree-zero
summands recover $A$ and $C$ as $K$-module retracts of $B$.
These observations explain the first two flatness equivalences
and the componentwise statements. The last equivalence uses a
different fact: a flat quotient has zero conormal module. A
homogeneous ideal with no degree-zero part cannot equal its
square unless it vanishes. Nonnegative grading is essential to
that induction.

Augmentation compatibility makes $\varphi v_u$ the projection
onto the summand $K\otimes C$. A change of section then changes
the inverse decomposition by an operator that strictly lowers
the $C$-degree. Its geometric-series inverse is finite in every
total degree. No finite generation is needed for this argument.
Finite projectivity enters only when equal Hilbert coefficients
are used to turn an existing surjection into an isomorphism.

For the local theorem, first reduce the source ring modulo all
powers of its maximal ideal. Over an Artinian source, formal
projectivity is the vanishing of a filtered colimit of Ext groups
against every module. A finite filtration reduces the test
modules to residue-field vector spaces. Duality identifies their
Ext groups with Hom out of Tor. Testing against the entire Tor
space and its identity map makes the vanishing uniform. Finally,
Artin--Rees compares this pro-Tor system with the reductions of
one finite module. Nakayama's lemma and the local flatness
criterion finish the proof. Finiteness over $B$, rather than
over $A$, is exactly what makes that last module finite.

For the strict form, work over a local base with nilpotent maximal
ideal. Artin--Rees supplies a finite sequence of target-adic
neighbourhoods. A residue-field basis adapted to their images
lifts to a basis of the flat module. The span of the chosen
deep basis vectors has free quotient; repeated Artin--Rees
reduction makes this span open after finitely many steps.
Applying this construction to the Artinian quotients of the
original base gives the required cofinal free quotients.

\section{The graded flatness classification}\label{section-graded-flatness}

This section proves Theorem~A and exhibits the failed implication
in the first flatness question on scan 098.

\begin{proof}[Proof of Theorem~A]
The degree-zero component of $u$ is the identity of $K$, since
$\varphi_0$ is the identity. Thus the restriction of $v_u$ to
$A\otimes_K C_0=A$ is $\psi$, and $\psi$ is injective.

By hypothesis $B\simeq A\otimes_K C$ as an $A$-module. If $C$
is $K$-flat, base change makes $B$ flat over $A$. Conversely,
base change of an $A$-flat $B$ along the augmentation $A\to K$
gives the flat $K$-module
\[
 K\otimes_A B\simeq K\otimes_A(A\otimes_K C)\simeq C.
\]
This uses Stacks, Tag 00HI. If both $A$ and $C$ are $K$-flat,
the same base change and composition of flatness, Tag 00HC,
show that $A\otimes_K C$ is $K$-flat. Conversely,
$A\otimes_K C_0$ and $A_0\otimes_K C$ are direct summands
of $A\otimes_K C$ as $K$-modules, so their flatness follows
from that of $B$.

More precisely, in each degree
\begin{equation}\label{eq-graded-decomposition}
 B_n\simeq\bigoplus_{i+j=n} A_i\otimes_K C_j.
\end{equation}
The two endpoint summands are $A_n$ and $C_n$ when $n>0$,
and the degree-zero statement is $K\simeq K\otimes_K K$.
Direct summands preserve each of flatness, projectivity and
finite projectivity. Conversely, tensor products of two flat
modules are flat; tensor products of two projective modules
are projective, since each is a direct summand of a free
module; and in the finite projective case the free modules
can be taken finite. The sum in \eqref{eq-graded-decomposition}
is finite. Applying these standard module properties gives all
three componentwise equivalences. The projective descriptions
are Stacks, Tags 05CF and 00NX.

It remains to determine when $C$ is $B$-flat. Set
$I=\ker\varphi$. Since $\varphi$ is split surjective, $C=B/I$;
the ideal $I$ is homogeneous and $I_0=0$. Flatness of $C$
would make $I\otimes_B C\to B\otimes_B C$ injective.
This map is zero, so $I/I^2=0$, equivalently $I=I^2$.
The same calculation is the conormal form of Stacks, Tag 00M6.
In degree one, $(I^2)_1=0$, so $I_1=0$. If $I_d=0$ for
$d<n$, every product contributing to $(I^2)_n$ has two
positive degrees less than $n$, and is zero. Induction gives
$I=0$. Thus $\varphi$ is an isomorphism and $u=\varphi^{-1}$.

For $a\in A_n$ with $n>0$, set $c=\varphi\psi(a)\in C_n$.
Then
\[
 v_u(a\otimes1-1\otimes c)=\psi(a)-u(c)=0.
\]
The two terms lie in distinct direct summands of
\eqref{eq-graded-decomposition}. Injectivity of $v_u$ therefore
gives $a=0$. Hence $A=K$. Conversely, if $A=K$, then $v_u=u$
is an isomorphism and $\varphi=u^{-1}$; consequently $C$ is
free of rank one as a $B$-module.
\end{proof}

\begin{example}[A good decomposition with a nonflat quotient]
\label{example-graded-dual-number-nonflat}
Let $K=\mathbf F_2$, $A=B=K[e]/(e^2)$ with $e$ in degree one,
$C=K$, $\psi=\mathrm{id}$, $\varphi(e)=0$, and $u$ the
constant section. Then $v_u:A\otimes_K K\to A$ is an
isomorphism. All graded pieces are finite free: their ranks
are $1,1,0,\ldots$ for $A,B$ and $1,0,0,\ldots$ for $C$.
Nevertheless $C$ is not flat over $B$.
\end{example}
\begin{proof}
Let $I=(e)$. The injection $I\hookrightarrow B$ becomes
\[
 I\otimes_B C=I/I^2\longrightarrow B\otimes_B C=C.
\]
Its source is one-dimensional over $K$ and its target image is
zero, because $e$ maps to zero in $C$. Thus tensoring with $C$
does not preserve this injection. This checks the proposed
implication under even the finite-projective good conditions.
\end{proof}

\section{Sections, kernels and Hilbert series}\label{section-sections}

This section proves the corrected section criterion and shows
which hypotheses each archival assertion needs.

\begin{proof}[Proof of Theorem~B]
Assume first $\ker\varphi=\psi(A_+)B$. For $b\in B_n$,
the difference $b-u\varphi(b)$ lies in this kernel. Taking
homogeneous components, write it as a finite sum
$\sum_j\psi(a_j)b_j$ with $\deg a_j>0$ and
$\deg b_j<n$. In degree zero the map $v_u$ is the identity.
Induction on $n$ expresses each $b_j$ as an image of $v_u$,
and its $A$-linearity expresses $b$ as such an image too.
Thus $v_u$ is surjective.

Conversely, by augmentation compatibility,
\begin{equation}\label{eq-projection}
 \varphi v_u=(\epsilon_A\otimes\mathrm{id}_C):
 A\otimes_K C\longrightarrow C,
\end{equation}
where $\epsilon_A:A\to K$ is the augmentation. If $v_u$ is
surjective and $b\in\ker\varphi$, choose $z$ with $v_u(z)=b$.
Equation~\eqref{eq-projection} says the $A_0\otimes C$
component of $z$ is zero. All its other components have
positive $A$-degree, so $b\in\psi(A_+)B$. The reverse
inclusion follows from \eqref{eq-augmentation}. This proves (i).

For (ii), suppose $v_u$ is bijective and let $u'$ be another
graded section. Put $w=v_u^{-1}v_{u'}=1+N$, an $A$-linear
endomorphism of $A\otimes_K C$. For a homogeneous $c\in C_j$,
the difference $u'(c)-u(c)$ belongs to $\ker\varphi$.
By \eqref{eq-projection}, its inverse image under $v_u$ has
only positive $A$-degrees, hence only $C$-degrees less than $j$.
$A$-linearity then shows that $N$ strictly lowers $C$-degree
on every summand $A_i\otimes C_j$. On total degree $n$,
$N^{n+1}=0$. The inverse of $1+N$ in that degree is
$1-N+N^2-\cdots+(-N)^n$. The inverses in all degrees give
a graded inverse, proving that $v_{u'}$ is bijective.

For (iii), the map in each degree is a surjection from the
finite projective module on the right of
\eqref{eq-graded-decomposition} onto $B_n$. Tensoring with
$\kappa(x)$ preserves surjectivity and gives the asserted
inequality of dimensions. If equality holds, the surjection
splits because $B_n$ is projective. Its kernel is a finite
projective direct summand of the source and has rank zero
at every prime, so is zero by the finite locally free
description, Stacks, Tag 00NX. Thus every $v_{u,n}$ is an
isomorphism. The converse follows by taking dimensions.
When $K$ is local, equality at its closed point says that
this finite kernel has zero residue module; Nakayama's
lemma already makes it zero. This proves the last assertion.
\end{proof}

\begin{corollary}[The degree-one form of the kernel criterion]
\label{corollary-graded-degree-one-kernel}
In the graded setting of Section~1, suppose $A$ is generated
as a $K$-algebra by $A_1$. Then $\ker\varphi=\psi(A_+)B$
if and only if $\ker(\varphi_1)=\psi(A_1)$ and the ideal
$\ker\varphi$ is generated by its degree-one part.
\end{corollary}
\begin{proof}
Generation of $A$ in degree one gives
$\psi(A_+)B=\psi(A_1)B$. The degree-one component of this
ideal is exactly $\psi(A_1)$, since $B_0=K$ and $B$ has
no negative degrees. The kernel equality therefore implies
both conditions. Conversely, those two conditions give
$\ker\varphi=\ker(\varphi_1)B=\psi(A_1)B=\psi(A_+)B$.
This proves the marginal refinement on scan 096; it needs
no additional compatibility assumption.
\end{proof}

\begin{example}[Surjectivity without the kernel equality]
\label{example-graded-kernel-missing-augmentation}
Without augmentation compatibility, Theorem~B(i) fails. Take
$K=\mathbf F_2$, $A=B=C=K[e]/(e^2)$, and let both maps
and the section be the identity. Then $v_u$ is surjective
but $\ker\varphi\ne\psi(A_+)B$.
\end{example}
\begin{proof}
Here $v_u$ is multiplication, which is surjective because
$1\otimes b$ maps to $b$. On the other hand,
$\ker\varphi=0$, whereas $\psi(A_+)B=(e)\ne0$.
The omitted condition would have required $e$ to map to zero
under $\varphi\psi$; it maps to itself.
\end{proof}

\begin{example}[A change of algebra section destroys bijectivity]
\label{example-graded-section-dependence}
Let $K$ be a field, $A=K[x]$, $B=K[x,t]$, $C=K[t]$, with
each variable in degree one. Put $\psi(x)=x$ and
$\varphi(x)=\varphi(t)=t$. Both $u(t)=t$ and $u'(t)=x$
are graded algebra sections of $\varphi$. The map $v_u$
is an isomorphism, but $v_{u'}$ is neither injective nor
surjective. Every graded component is finite free over $K$.
\end{example}
\begin{proof}
Identify $A\otimes_K C$ with $K[X,T]$. The first map sends
$X$ to $x$ and $T$ to $t$, and is the usual polynomial
isomorphism. The second sends both $X$ and $T$ to $x$.
Its image is $K[x]$, which omits $t$, and its kernel contains
the nonzero polynomial $X-T$. Each section is a right inverse
because $\varphi(x)=\varphi(t)=t$. In total degree $n$, the
dimensions of $A_n,C_n$ are one and that of $B_n$ is $n+1$.
Thus finite projectivity does not repair section independence
when augmentation compatibility is absent.
\end{proof}

\begin{example}[Splitting gives no Hilbert upper bound]
\label{example-graded-splitting-no-hilbert-bound}
Let $K=\mathbf F_2$, $A=C=K$, $B=K[e]/(e^2)$, and use
the augmentation $B\to C$ and constant inclusions for
$\psi,u$. All graded pieces are finite free, but
$P_B=1+T$ and $P_AP_C=1$. Hence the coefficientwise upper
bound fails in degree one.
\end{example}
\begin{proof}
The constant section splits the augmentation. The only
positive-degree piece in these three algebras is $B_1=Ke$,
so the stated Hilbert series follow directly. The map
$v_u:K\to B$ has image the constants, and is not surjective.
\end{proof}

\begin{example}[Equal Hilbert series give no surjectivity]
\label{example-graded-hilbert-equality-no-surjectivity}
Let $K=\mathbf F_2$, $A=B=K[e]/(e^2)$, $C=K$, and let
both $\psi:A\to B$ and $\varphi:B\to C$ kill $e$.
Use the constant section $u$. Augmentation compatibility
holds, all graded pieces are finite free, and
$P_A=P_B=1+T$, $P_C=1$. Nevertheless $v_u$ is not bijective.
\end{example}
\begin{proof}
The map $\psi$ is the composite of augmentation and inclusion
of constants, so is a graded algebra map. Under
$A\otimes_K K=A$, the map $v_u$ is this same $\psi$.
It has image $K\subsetneq B$ and kernel $Ke\ne0$.
The Hilbert identity therefore does not supply the missing
surjectivity, even with the other stated hypotheses.
\end{proof}

\begin{samepage}
\begin{corollary}[The polynomial-extension conclusion]
\label{corollary-graded-polynomial-extension}
Assume augmentation compatibility and let
$C=K[t_1,\ldots,t_r]$, with each $t_i$ homogeneous of positive
degree. The good conditions of Section~1 hold if and only if
there is a graded $A$-algebra isomorphism
\[
 A[T_1,\ldots,T_r]\xrightarrow{\sim}B
\]
carrying the constant inclusion to $\psi$ and carrying $\varphi$
to the quotient map induced by $A\to K$ and $T_i\mapsto t_i$.
With these polynomial generators fixed, such isomorphisms
correspond exactly to graded algebra sections $C\to B$ of $\varphi$.
\end{corollary}
\end{samepage}
\begin{proof}
Under the good conditions, choose homogeneous lifts $b_i\in B$
of the $t_i$. The map $u_0:C\to B$ defined by $t_i\mapsto b_i$
is a graded algebra section. Theorem~B(ii) makes $v_{u_0}$
bijective. Since $u_0$ is multiplicative and $B$ is commutative,
$v_{u_0}$ is an $A$-algebra map. The identification
$A\otimes_K C=A[T_1,\ldots,T_r]$ gives the required isomorphism,
and augmentation compatibility gives the required quotient map.
Conversely, such an isomorphism transports the constant
polynomial section to a section whose comparison map is
bijective. Theorem~B(ii) then gives bijectivity for the
initially chosen graded linear section as well.
The two constructions are inverse because an
$A$-algebra map from a polynomial algebra is determined by
the images of the $T_i$. This proves Corollary 2 on scan 099
with its augmentation hypothesis explicit. Example~
\ref{example-graded-section-dependence} shows that this
hypothesis cannot be dropped from the quotient diagram.
\end{proof}

\begin{proposition}[Normalizing lifts of indecomposables]
\label{proposition-graded-indecomposable-normalization}
Let $\varphi:B\twoheadrightarrow C=K[t_1,\ldots,t_r]$ be
a surjective map of the connected graded algebras of Section~1,
with $\deg(t_i)>0$. Let $\sigma:C_+/C_+^2\to B_+$ be a graded
$K$-linear right inverse of the map induced by $\varphi$.
Define $u_0:C\to B$ by $u_0(t_i)=\sigma(\overline t_i)$.
Then $\theta=\varphi u_0$ is a graded algebra automorphism
of $C$, and $u_0\theta^{-1}$ is a graded algebra section of
$\varphi$. The map $u_0$ itself need not be a section, and
the normalization need not be injective as a function of $\sigma$.
\end{proposition}
\begin{proof}
The classes $\overline t_i$ are a homogeneous $K$-basis of
$C_+/C_+^2$. The right-inverse condition gives
$\theta(t_i)=t_i+p_i$, where $p_i\in C_+^2$ is homogeneous
of degree $\deg(t_i)$. Every monomial in $p_i$ has at least
two positive-degree factors; each variable occurring in it
therefore has degree strictly less than $\deg(t_i)$.
Order the variables by degree. Recursively replacing
$t_i$ by $t_i-p_i$ expressed in the already inverted
lower-degree variables constructs a graded inverse of $\theta$.
Both composite substitutions fix every generator, by induction
on degree, so this is a two-sided inverse over any $K$.
It follows that $\varphi u_0\theta^{-1}=\mathrm{id}_C$.

For the failure of the unnormalized assertion, take a field $K$,
$B=C=K[x,y]$, $\varphi=\mathrm{id}$, $\deg x=1$ and
$\deg y=2$. The choices $\sigma(\overline x)=x$ and
$\sigma(\overline y)=y+x^2$ define the required graded
linear lift. They give $u_0(x)=x$, $u_0(y)=y+x^2$, so
$\varphi u_0\ne\mathrm{id}$. Its normalization is the
identity, which is also the normalization of the standard
lift $\overline x\mapsto x$, $\overline y\mapsto y$.
Thus every such lift yields a section after normalization,
but raw indecomposable lifts do not parameterize sections
bijectively as the final bracket on scan 099 suggests.
\end{proof}

The four finite examples over $\mathbf F_2$ are also checked by the
program \emph{Graded flatness checks}, available through the
workbench. It forms the balanced tensor relations for the
nonflat quotient and checks the finite algebra maps and ranks.
The written calculations above are the proofs of the examples.

\section{Formal projectivity and the target topology}

This section gives Deligne's argument with the uniform
vanishing and finite-module hypotheses made explicit.

For an inverse system $(V_r)$ of modules, say it is
\emph{pro-zero} if, for every $r$, some transition
$V_s\to V_r$ with $s\geq r$ is the zero map. This is
stronger than the vanishing of its ordinary inverse limit.
The following elementary test identifies the quantifier
needed in the proof. It is the zero-object, vector-space
specialization of the pro-object description in Stacks,
Tag 0G2X; the short identity test is written out here.

\begin{lemma}[Testing all vector-space targets]
\label{lemma-prozero-vector-space-test}
Let $k$ be a field and $(V_r)$ an inverse sequence of
$k$-vector spaces. Then $(V_r)$ is pro-zero if and only if
\[
 \varinjlim_r\Hom_k(V_r,N)=0
 \quad\text{for every }k\text{-vector space }N.
\]
\end{lemma}
\begin{proof}
If a transition $V_s\to V_r$ is zero, precomposition kills
every map $V_r\to N$. Thus pro-zero implies all the displayed
colimits vanish. Conversely, fix $r$ and take $N=V_r$.
The class of $\mathrm{id}_{V_r}$ must die in the filtered
colimit. At some $s\geq r$, its image is the transition
$V_s\to V_r$, so that transition is zero. Since $r$ was
arbitrary, the inverse system is pro-zero.
\end{proof}

\begin{proof}[Proof of Theorem~C]
For $s\geq1$, put $A_s=A/\mathfrak m^s$,
$B_s=B/\mathfrak m^sB$ and $M_s=M/\mathfrak m^sM$.
Give $M_s$ its quotient $\mathfrak n$-adic topology.
An $A$-linear map from $M$ to an $A_s$-module factors
through $M_s$, and it is continuous exactly when the induced
map from $M_s$ is continuous. Every open ideal of $A$
contains a power of $\mathfrak m$. The lifting definition
therefore says that $M$ is formally projective precisely
when every $M_s$ is formally projective over the discrete
Artinian local ring $A_s$.

Likewise, flatness of $M$ implies flatness of all $M_s$
by base change. Conversely, if all $M_s$ are flat over
$A_s$, Stacks, Tag 0523, applied with the ideal
$\mathfrak m\subset A$ and the finite $B$-module $M$,
gives flatness after localization at every prime of $B$
containing $\mathfrak mB$. In particular it gives flatness
at $\mathfrak n$; since $B$ is local, this is $M$ itself.
It is enough to prove the theorem when $A$ is Artinian.

Assume now that $(A,\mathfrak m)$ is Artinian local, and
write $k=A/\mathfrak m$. For $r\geq1$, put
$X_r=M/\mathfrak n^rM$, and, for any $A$-module $N$, put
\[
 T^i(N)=\varinjlim_r\Ext_A^i(X_r,N).
\]
The continuous Ext criterion in the proof of Paper VII,
Theorem B(i) \citep{VolumeVII}, gives
\begin{equation}\label{eq-formal-ext-test}
 M\text{ formally projective over }A
 \quad\Longleftrightarrow\quad T^1(N)=0
 \text{ for every }A\text{-module }N.
\end{equation}
It applies here because the source ring is discrete and
$\mathfrak n^rM$ is a decreasing basis of open submodules.
Explicitly, $T^0(N)=\Hom_{A,\cont}(M,N)$, and the criterion
is the lifting condition read in the long exact Ext sequence;
the converse uses an embedding into an injective module.

There is a finite integer $h$ with $\mathfrak m^h=0$.
Every $A$-module $N$, however large, has the finite filtration
\[
 N\supset\mathfrak mN\supset\cdots\supset\mathfrak m^hN=0,
\]
whose quotients are $k$-vector spaces. Filtered colimits of
modules are exact. The long exact Ext sequences of these
successive extensions show that $T^1$ vanishes on every
$A$-module if and only if it vanishes on every $k$-vector
space. No finite-length assumption on $N$ is used.

For a $k$-vector space $N$, and any $A$-module $X$, there
is a natural isomorphism
\begin{equation}\label{eq-ext-tor-duality}
 \Ext_A^1(X,N)\simeq
 \Hom_k\bigl(\Tor_1^A(X,k),N\bigr).
\end{equation}
This is the field-valued form of derived tensor--restriction
adjunction, Stacks, Tag 0GMT. To check this form directly,
take a free $A$-resolution $F_\bullet\to X$.
The complexes $\Hom_A(F_\bullet,N)$ and
$\Hom_k(F_\bullet\otimes_A k,N)$ are naturally equal,
and the exactness of $\Hom_k(-,N)$ identifies their first
cohomology with Hom from the first homology of
$F_\bullet\otimes_A k$. This argument also proves
naturality for the transition maps $X_s\to X_r$.
Consequently \eqref{eq-formal-ext-test}, finite filtration,
and Lemma~\ref{lemma-prozero-vector-space-test} give
\begin{equation}\label{eq-formal-protor-test}
 M\text{ formally projective}
 \quad\Longleftrightarrow\quad
 \bigl\{\Tor_1^A(X_r,k)\bigr\}_r\text{ is pro-zero}.
\end{equation}
The vector spaces in the lemma may be infinite-dimensional;
testing the identity of each one is what yields a zero
transition uniformly on the whole space.

Choose a free resolution $P_\bullet\to k$ over $A$ with
each $P_i$ finite free, possible because $A$ is Noetherian
and $k$ is finite. The three-term complex
\[
 P_2\otimes_A M\longrightarrow P_1\otimes_A M
 \longrightarrow P_0\otimes_A M
\]
consists of finite $B$-modules. Its middle homology is
$H=\Tor_1^A(M,k)$, also finite over the Noetherian ring $B$.
Reduction of this complex modulo $\mathfrak n^r$ has middle
homology $\Tor_1^A(X_r,k)$. Apply the known Artin--Rees
homology comparison, Stacks, Tag 0EGU, with coefficient
ring $B$ and ideal $\mathfrak n$. It gives an isomorphism
of pro-modules
\begin{equation}\label{eq-homology-pro-comparison}
 \bigl\{\Tor_1^A(X_r,k)\bigr\}_r
 \simeq \{H/\mathfrak n^rH\}_r.
\end{equation}
The two systems are therefore pro-zero simultaneously.
All transition maps on the right are surjective. If that
system is pro-zero, some transition onto $H/\mathfrak nH$
is zero, and therefore $H/\mathfrak nH=0$. Nakayama's
lemma gives $H=0$. Conversely, $H=0$ plainly makes the
system pro-zero. Thus formal projectivity is equivalent to
$\Tor_1^A(M,k)=0$. By the local criterion for flatness,
Stacks, Tag 00MK, this is equivalent to $A$-flatness of
the finite $B$-module $M$. The reduction to the Artinian
quotients already proved now finishes the general case.
\end{proof}

\begin{lemma}[Cofinal free quotients over a nilpotent local base]
\label{lemma-cofinal-free-artinian-base}
Let $(R,\mathfrak a)$ be a local ring with $\mathfrak a^h=0$
for some $h\geq1$, let $(S,\mathfrak t)$ be a Noetherian local
$R$-algebra, and let $N$ be a finite $S$-module that is flat
over $R$. For every $r\geq1$ there are an $R$-submodule $G$
and an integer $s\geq r$ such that
\[
 \mathfrak t^sN\subseteq G\subseteq\mathfrak t^rN,
 \qquad N/G\text{ is free over }R.
\]
The submodule $G$ is open in the $\mathfrak t$-adic topology;
it need not be an $S$-submodule.
\end{lemma}
\begin{proof}
The submodule $\mathfrak aN$ is a finite $S$-module because
$N$ is finite and $S$ is Noetherian. Artin--Rees, Stacks,
Tag 00IN, gives $c\geq1$ such that
\[
 \mathfrak t^jN\cap\mathfrak aN
 \subseteq\mathfrak a\mathfrak t^{j-c}N
 \quad(j\geq c).
\]
Set $r_i=r+(h-i)c$ for $0\leq i\leq h$, and put
\[
 V_i=(\mathfrak t^{r_i}N+\mathfrak aN)/\mathfrak aN
 \subseteq N/\mathfrak aN.
\]
These vector spaces over $k=R/\mathfrak a$ form a finite
increasing flag $V_0\subseteq\cdots\subseteq V_h$.
Extend bases successively to choose a basis of
$N/\mathfrak aN$ adapted to this entire finite flag.
For a basis vector in $V_h$, lift it in
$\mathfrak t^{r_i}N$ for the smallest $i$ such that it
belongs to $V_i$. Lift the remaining basis vectors arbitrarily.
Since $r_i$ decreases with $i$, all the lifts of the basis
vectors spanning $V_i$ lie in $\mathfrak t^{r_i}N$.
The basis-lifting theorem over a local ring with nilpotent
maximal ideal, Stacks, Tag 051F, says that these lifts form
a free $R$-basis of $N$. It applies in arbitrary rank.

Let $G$ be the span of the lifted basis vectors belonging
to $V_h$, and let $\pi:N\to F=N/G$ be the quotient.
The module $F$ is free and $G\subseteq\mathfrak t^rN$.
If $z\in\mathfrak t^{r_i}N$ with $i<h$, choose a finite
$R$-linear combination $g$ of the lifted basis vectors for
$V_i$ with the same image as $z$ modulo $\mathfrak aN$.
Then $g\in G\cap\mathfrak t^{r_i}N$, and
\[
 z-g\in\mathfrak t^{r_i}N\cap\mathfrak aN
 \subseteq\mathfrak a\mathfrak t^{r_{i+1}}N.
\]
Consequently
$\pi(\mathfrak t^{r_i}N)\subseteq
\mathfrak a\pi(\mathfrak t^{r_{i+1}}N)$.
Iterating exactly $h$ times gives
$\pi(\mathfrak t^{r_0}N)\subseteq\mathfrak a^hF=0$.
Thus $\mathfrak t^{r_0}N\subseteq G$, proving the result
with $s=r_0$. Only an $R$-linear projection was used.
\end{proof}

\begin{corollary}[Strict formal projectivity in the local criterion]
\label{corollary-target-adic-strict-projectivity}
Under the hypotheses of Theorem~C, the following are equivalent:
$M$ is $A$-flat; $M$ is formally projective for the specified
topologies; and $M$ is strictly formally projective.
More precisely, if these conditions hold, then for every
$q\geq r\geq1$ there is an open $A$-submodule $W\subset M$
such that
\[
 \mathfrak m^qM\subseteq W\subseteq\mathfrak n^rM,
 \qquad M/W\text{ is free over }A/\mathfrak m^q.
\]
\end{corollary}
\begin{proof}
Assume $M$ is $A$-flat. Apply
Lemma~\ref{lemma-cofinal-free-artinian-base} to
$R=A/\mathfrak m^q$, $S=B/\mathfrak m^qB$ and
$N=M/\mathfrak m^qM$. Let $W$ be the inverse image of $G$.
It is open, contains $\mathfrak m^qM$, and satisfies
\[
 W\subseteq\mathfrak m^qM+\mathfrak n^rM
 =\mathfrak n^rM,
\]
where the equality uses $q\geq r$ and locality. Its quotient
is the free $R$-module $N/G$. Taking the pairs of open
ideals $\mathfrak m^q$ and open submodules $W$ for all
$q\geq r$ gives simultaneously cofinal systems in the two
topologies. Their projective quotients are precisely the
condition called strict formal projectivity in
EGA~$0_{\mathrm{IV}}$, 19.2.3. That same paragraph proves
strict formal projectivity implies formal projectivity.
Theorem~C then gives flatness, completing the equivalence.
No compatibility of the chosen free bases as $q$ varies
is required or asserted.
\end{proof}

\section{The archival statements and their scope}

This section records exactly which assertions of the two
sources are answered. In scans 096--099, the direction of
the displayed map $u:C\to B$ and the stated surjectivity
mean that $u$ is a right inverse of $\varphi$, although the
wording calls it a left inverse. We use the displayed
splitting condition $\varphi u=\mathrm{id}$.

On scan 096, the kernel criterion implies surjectivity by
degree induction, while the converse needs augmentation
compatibility. Corollary~\ref{corollary-graded-degree-one-kernel}
also proves its marginal refinement when $A$ is generated in
degree one. On scan 097, injectivity of $\psi$ and the
componentwise flat/projective equivalences hold under the
literal bijectivity hypothesis. Its marginal section
question has the positive answer in Theorem~B(ii), and
Example~\ref{example-graded-section-dependence} shows why
the additional compatibility cannot be omitted.

The Hilbert passage on scan 097 explicitly invokes only the
splitting assumption for its inequality. That reading is
refuted by Example~\ref{example-graded-splitting-no-hilbert-bound}.
The proposed converse from Hilbert equality, and hence the
corresponding equivalence in Corollary 1 on scan 098,
also need surjectivity. Example~\ref{example-graded-hilbert-equality-no-surjectivity}
checks this even under augmentation compatibility.
With surjectivity restored, the finite-projective
equivalences and the local closed-point test follow from
Theorems A and B. The page contains deletions and marginal
revisions; the examples address the written hypotheses,
without assigning an unrecorded final intention to their author.

Corollary~\ref{corollary-graded-polynomial-extension} proves the
polynomial-extension conclusion on scan 099 with augmentation
compatibility. Proposition~\ref{proposition-graded-indecomposable-normalization}
distinguishes exact polynomial-generator lifts from arbitrary
lifts modulo decomposables and gives the normalization required
for the last bracket of that page.

For Deligne's proposition on scans 064--065, Theorem~C
proves both directions for exactly the two specified
maximal-ideal topologies. Lemma~\ref{lemma-prozero-vector-space-test}
replaces the abbreviated passage through products of Ext
groups by a direct test against arbitrary vector spaces.
The Artin--Rees step concerns finite $B$-modules obtained
from a resolution over $A$ with finite free terms, so it needs no
assumption that $M$ be finite over $A$.

\subsection*{What remains open}

No assertion of the two graded flatness and formal-projectivity
families treated here is left with a proof gap. This paper
does not address Deligne's distinct simplification proposals
for EGA~$0_{\mathrm{IV}}$, 19.4.6--19.4.7, on the remainder
of scan 065. The Noetherian and finite-module hypotheses
are not removed. Strict formal projectivity concerns suitable
open $A$-submodules; it does not assert that the usual
quotients $M/\mathfrak n^rM$ are flat over $A$.

\subsection*{Method and availability}

The mathematics and text were produced by GPT-6 Astra
(OpenAI), ChatGPT Pro mode, on 29 November 2026. The three main statements
were reconstructed from their statements alone by a separate
instance of the same model, and the resulting proofs were
reviewed in full. The finite calculations were rerun
and independently implemented. These are same-model checks.
Before posting, on 30 November 2026, Claude Opus~5.5 (Anthropic) at effort max read every proof and every page; the citations of EGA were checked against the French edition of the EGA, FGA and SGA site
\url{https://kokunoyumeto.github.io/ega-fga-sga/}.
No human or proof assistant has verified this paper.
Our text is dedicated to the public domain under CC0 1.0.
Programs and check records are available at
\href{\workbenchurl}{the schemes and moduli workbench};
the permanent address of the records is
\href{\recordurl}{the mathematics workbenches register}.

\begingroup
\hyphenpenalty=10000
\exhyphenpenalty=10000

\endgroup
\end{document}